\documentclass[12pt]{article}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheoremstyle{plainsl}
{8pt plus 2pt minus 4pt}
{8pt plus 2pt minus 4pt}
{\slshape}
{0pt}
{\bfseries}
{.}
{5pt plus 1pt minus 1pt}
{}
\theoremstyle{plainsl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\I}{\mathcal I}
\newcommand{\coeff}[1]{[x^{#1}]}

\title{Positive rational quadrature for polynomials}
\author{GPT-6.2 Astra, with prompting by Darij Grinberg}
\date{\today}

\begin{document}

\maketitle

\begin{quote}
\textbf{Abstract.}
If a polynomial is nonnegative on an open interval,
why is the difference of
its antiderivative at the two endpoints nonnegative? Over $\mathbb{R}$,
this follows from basic measure theory. We prove this constructively
over any totally ordered field, and even over a partially ordered
commutative $\mathbb{Q}$-algebra in which $1/1,\ 1/2,\ 1/3,\ \ldots$
are positive. The proof uses a finite quadrature rule:
For each degree bound $d$, we express the integral
$\int_0^1 p(x) dx$ of a polynomial $p$ of degree $\leq d$ as a
positive weighted sum of values at rational fractions in the interval.

We also ask whether nonnegativity inside the interval implies nonnegativity
at its endpoints. We prove this over every totally ordered field and,
more generally, over any partially ordered field in which every square
is nonnegative. We give a counterexample over a totally ordered
$\mathbb{Q}$-algebra.

\medskip

\textbf{Manifest.} This note was written by GPT-6.2 Astra (Researcher subscription), written in response to my prompts. I have fully proofread it. I have preserved the original ``olympiad worksheet'' format, as this is a problem that has caught my attention back in my high school days.
\footnote{This work is in the public domain. --Darij}
\end{quote}

\section{The theory}

All polynomials here will be univariate; the variable is
called $x$. The base ring is assumed to be a $\Q$-algebra.
Given a polynomial $p$, write
\[
\I(p)=F(1)-F(0), \quad
\text{where $F$ is an antiderivative of $p$ (that is, a polynomial with $F'=p$).}
\]
We call this value $\I(p)$ the \emph{integral} of $p$,
as it is an algebraic definition of $\int_0^1 p(x) dx$.
In particular, $\I(x^k)=1/(k+1)$. We first work over $\Q$.
The following is our main result:

\begin{theorem}\label{thm.d-rule}
For each integer $d\geq 0$, one can construct rational numbers
$0<t_1<t_2<\cdots<t_s<1$ and positive rational numbers
$w_1,w_2,\ldots,w_s$ with $\sum_i w_i=1$ such that
\[
  \text{every polynomial $p$ of degree at most $d$ satisfies}
  \qquad \I(p)=\sum_{i=1}^s w_i p(t_i).
\]
\end{theorem}

Such a choice of rational numbers $t_1,t_2,\ldots,t_s$ and
$w_1,w_2,\ldots,w_s$ will be called a
\emph{positive rational quadrature rule exact
through degree $d$}, or, for short, a \emph{rule
in degree $\leq d$}. The numbers $t_i$ are called its
\emph{nodes}, and the numbers $w_i$ are called its \emph{weights}.
From the viewpoint of numerical analysis (where this notation
originates), the rule is a formula for computing $\I(p)$ by
sampling $p$ at finitely many points (the nodes) and taking a
fixed linear combination of the sampled values (using the weights
as the coefficients).

\begin{proof}[Proof of Theorem~\ref{thm.d-rule}]
The cases $d \leq 1$ are easy:
The midpoint rule $\I(p)=p(1/2)$ holds for $p=1$ and $p=x$, hence for
every polynomial of degree at most $1$.

Now fix $d\geq 2$ and suppose
we have a rule in degree $\leq d-1$ with nodes $t_i$ and weights $w_i$.
Let $D$ be a common positive denominator of its nodes and
set $N=D+1$.

Given a polynomial $p$ of degree at most $d$, we seek a polynomial $q$ of degree at
most $d-1$ with the same integral. Subdivide the interval $[0,1]$ into
$N$ equal parts and form the average
\[
   (A_Np)(x)=\frac{1}{N}\sum_{j=0}^{N-1}
        p\!\left(\frac{x+j}{N}\right).
\]
This averaging operation $p \mapsto A_Np$
preserves the integral. Indeed, if $F'=p$, then
$N F((x+j)/N)$ is an antiderivative of $p((x+j)/N)$
(by the chain rule). Consequently, for each $j$, we have
$\I(p((x+j)/N)) = NF((j+1)/N) - NF(j/N)$. Therefore,
\begin{align}
  \I(A_Np)
  &=
  \dfrac{1}{N} \sum_{j=0}^{N-1}\left(
     NF\!\left(\frac{j+1}{N}\right)-NF\!\left(\frac{j}{N}\right)
  \right)
  = \sum_{j=0}^{N-1}\left(
     F\!\left(\frac{j+1}{N}\right)-F\!\left(\frac{j}{N}\right)
  \right)
  \nonumber\\
  &=F(1)-F(0) \qquad \left(\text{by the telescope principle}\right)
  \nonumber\\
  &=\I(p).
  \label{eq:IAnp}
\end{align}

On the other hand, denoting by $\coeff{m}{f}$ the $x^m$-coefficient
of any polynomial $f$, we have
$\coeff{d}(A_Np)=N^{-d}\coeff{d}p$, since substituting $(x+j)/N$ for $x$
in a polynomial of degree $\leq d$ multiplies its $x^d$-coefficient by
$N^{-d}$.
Thus the polynomial
\begin{equation}
  q=\frac{N^d A_Np-p}{N^d-1}
  \label{eq:q}
\end{equation}
has degree at most $d-1$ (since the $x^d$-coefficients of
$N^d A_Np$ and $p$ cancel out in the difference)
and satisfies $\I(q)=\I(p)$
(by \eqref{eq:IAnp}). Applying the old rule to $q$, we thus
obtain
\begin{equation}
  \I(p)=\sum_i w_i q(t_i).
  \label{eq:old-rule-Ip}
\end{equation}

It remains to see why each $q(t_i)$ is a positive weighted average of
values of $p$. This is where our choice of $N$ as $D+1$
(with $D$ being a common positive denominator of the $t_i$) enters.
For each $i$, the integer $j_i := (N-1)t_i = Dt_i$ satisfies
$0\leq j_i<N$ (since $0 < t_i < 1$) and
$(t_i+j_i)/N=t_i$. To compute $q(t_i)$, recall the definition of $q$:
\begin{align}
 (N^d-1)q(t_i)
 &= N^d(A_Np)(t_i)-p(t_i) \qquad \left(\text{by \eqref{eq:q}}\right) \nonumber\\
 &= N^{d-1}\sum_{j=0}^{N-1}p\!\left(\frac{t_i+j}{N}\right)-p(t_i)
 \qquad \left(\text{by the definition of $A_Np$}\right)
 \nonumber \\
 &= N^{d-1}\sum_{j=0}^{N-1}p\!\left(\frac{t_i+j}{N}\right)-p\left(\frac{t_i+j_i}{N}\right)
 \qquad\left(\text{since } t_i = (t_i+j_i)/N\right)
 \nonumber \\
 &= \sum_{j=0}^{N-1} p\!\left(\frac{t_i+j}{N}\right)
   \begin{cases}
     N^{d-1}-1, & \text{if } j=j_i;\\
     N^{d-1},   & \text{if } j\ne j_i.
  \end{cases}
  \label{eq:qti-interpolated-pre}
\end{align}
In the last equality we subtracted one copy of
$p\left(\frac{t_i+j_i}{N}\right)$ from the $j=j_i$ addend.
Its coefficient is now $N^{d-1}-1$, which is still positive since $d\geq2$
and $N=D+1>1$.
Since $N=D+1>1$ and $d>0$, we can solve \eqref{eq:qti-interpolated-pre}
for $q(t_i)$ by dividing by $N^d-1$; we thus obtain
\begin{align}
 q(t_i)
 &= \sum_{j=0}^{N-1} p\!\left(\frac{t_i+j}{N}\right)
    \cdot \dfrac{1}{N^d-1}
   \begin{cases}
     N^{d-1}-1, & \text{if } j=j_i;\\
     N^{d-1},   & \text{if } j\ne j_i.
  \end{cases}
  \label{eq:qti-interpolated}
\end{align}

We can now write down the new rule in degree $\leq d$.
For $1\leq i\leq s$ and
$0\leq j<N$, take the node $u_{i,j}$ and its weight $v_{i,j}$ to be
\[
  u_{i,j}=\frac{t_i+j}{N},
  \qquad
  v_{i,j}=\frac{w_i}{N^d-1}
  \begin{cases}
     N^{d-1}-1, & \text{if } j=j_i;\\
     N^{d-1},   & \text{if } j\ne j_i
  \end{cases}
\]
(note that these do not depend on $p$).
Substituting the expression \eqref{eq:qti-interpolated} for $q(t_i)$ into the old rule
\eqref{eq:old-rule-Ip} gives
\begin{equation}
   \I(p)=\sum_{i=1}^s w_i q(t_i)
        =\sum_{j=0}^{N-1}\sum_{i=1}^s v_{i,j}\,p(u_{i,j}).
   \label{eq:refined-rule}
\end{equation}
All weights $v_{i,j}$ are positive rationals since $w_i>0$, $N>1$ and
$d\geq2$. Their sum is $1$, as we see by taking $p=1$
in~\eqref{eq:refined-rule}. The nodes $u_{i,j}$ are rational and
occur in increasing
order in this double sum: for fixed $j$ we have
\[
  \frac{j}{N}<u_{1,j}<u_{2,j}<\cdots<u_{s,j}<\frac{j+1}{N},
\]
because $0<t_1<t_2<\cdots<t_s<1$. Thus~\eqref{eq:refined-rule} gives
the required rule in degree $\leq d$.
This completes the induction, and with it, the proof of
Theorem~\ref{thm.d-rule}.
\end{proof}

\section{Example: the first step}

Let us see what the rule constructed in the above proof looks like
in degree $\leq 2$.
Start with the midpoint $t_1=1/2$ and the weight $w_1 = 1$
(which define a rule in degree $\leq 1$), and
take $d=2$ and $D=2$, so that $N=3$. The three nodes of the refined
rule are $u_{1,0}=1/6$, $u_{1,1}=1/2$ and $u_{1,2}=5/6$.
Here $j_1=(N-1)t_1=1$, so the middle node $u_{1,1}$ coincides
with the old node $t_1$. To see what happens to its weight,
specialize~\eqref{eq:q} at $x=1/2$. This gives
\[
  8q(1/2)=3\bigl(p(1/6)+p(1/2)+p(5/6)\bigr)-p(1/2).
\]
Thus two of the three copies of $p(1/2)$ remain, giving the midpoint
weight $2/8=1/4$. Since the old rule gives $\I(p)=q(1/2)$
by~\eqref{eq:old-rule-Ip}, we obtain
\[
  \I(p)=\frac38\,p\!\left(\frac16\right)
        +\frac14\,p\!\left(\frac12\right)
        +\frac38\,p\!\left(\frac56\right).
\]
This is also exact in degree $3$, since both sides vanish on $(x-1/2)^3$
by symmetry, and the rule is already exact in degree $\leq 2$.

\section{Using the rule for proving inequalities}

We use the order conventions of Fuchs~\cite[Ch.~VI, \S1, pp.~105--106]{Fuchs}.
In a partially ordered ring, addition preserves the order and the product
of two nonnegative elements is nonnegative. The order is total if every
two elements are comparable. In either case $a<b$ means $a\leq b$ and
$a\ne b$.

\begin{corollary}
\label{cor.int-nonneg}
Let $K$ be a totally ordered field. Let $a\leq b$ in $K$, and let
$p\in K[x]$ be a polynomial nonnegative on the open interval $(a,b)$
(that is, satisfying $p(t) \geq 0$ for all $t \in (a,b)$).
If $F$ is a polynomial satisfying $F'=p$, then $F(b)-F(a)\geq 0$.
\end{corollary}

\begin{proof}
If $a=b$, then this is obvious, so we assume that $a<b$.

Choose an integer $d\geq \deg p$ and a rule in degree $\leq d$
(this exists by Theorem~\ref{thm.d-rule}).
This rule holds for all polynomials of degree $\leq d$ over $\Q$, thus in
particular for the polynomials $x^0,x^1,\ldots,x^d$ over $\Q$.
Since $\Q$ embeds into $K$ as a field (since $K$ is totally ordered),
this rule therefore holds
for the polynomials $x^0,x^1,\ldots,x^d$ over $K$ as well,
and hence (by $K$-linearity) also for any polynomial of degree
$\leq d$ over $K$.
In particular, we can thus apply the rule to the polynomial
$(b-a)p(a+(b-a)x)$. Since $\I((b-a)p(a+(b-a)x)) = F(b)-F(a)$
(because the formal derivative of
$F(a+(b-a)x)$ is $(b-a)p(a+(b-a)x)$), this gives the equality
\[
   F(b)-F(a) = \sum_{i=1}^s w_i\,(b-a)\,p\bigl(a+t_i(b-a)\bigr).
\]
Each sampling point $a+t_i(b-a)$ lies in $(a,b)$
(here we use $a<b$), and every factor
in each term on the right is nonnegative; hence the equality
yields $F(b) - F(a) \geq 0$.
\end{proof}

\begin{remark}
Let $R$ be a commutative $\Q$-algebra equipped with a partial order
making it a partially ordered ring. Its nonnegative cone
$R_{\geq0}=\{r\in R\mid 0\leq r\}$ is then closed under addition
and multiplication, because of the ordered-ring axioms. Assume also that
$\Q_{\geq0}\cdot 1_R\subseteq R_{\geq0}$. Then, the above proof of
Corollary~\ref{cor.int-nonneg} works in $R$.
Indeed, for a sampling point
$y_i=a+t_i(b-a)$, both $y_i-a=t_i(b-a)$ and
$b-y_i=(1-t_i)(b-a)$ belong to the cone. If $a<b$, then $b-a\ne0$,
and multiplication by either of the nonzero rational scalars $t_i$
and $1-t_i$ is invertible on $R$. Thus both differences are nonzero,
so $a<y_i<b$ even when $R$ has zero divisors.

The condition $\Q_{\geq0}\cdot 1_R\subseteq R_{\geq0}$
is necessary if $1_R\geq 0$ and the assertion is to hold for
all polynomials. Applying it on $(0,1)$ to $x^{n-1}$ gives
$(1/n)1_R\geq0$ for every $n\geq1$.

For example, on the ring $\Q$ define $u\preceq v$ to mean that
$v-u$ is a nonnegative integer. This is a ring partial order with
nonnegative cone $\mathbb Z_{\geq0}$. Its interval $[0,1]$ consists
of $0$ and $1$, so the open interval is empty. In particular,
$p(x)=x$ is nonnegative on $(0,1)$. Yet $\I(p)=1/2$
lies outside the cone.
\end{remark}

\paragraph{Application to a Polish Mathematical Olympiad problem.}
Problem~3 of the final round of the 43rd Polish Mathematical Olympiad
(1991--92) asks for an inequality over the reals.\footnote{The
problem sheet is available at \url{https://imomath.com/othercomp/Pol/PolMO392.pdf}.}
We prove it over any totally ordered field $K$. Let $n$ be a positive
integer and let $a_1,a_2,\ldots,a_n\in K$. Then
\begin{equation}
 \sum_{i=1}^n\sum_{j=1}^n\frac{a_i a_j}{i+j} \geq 0.
 \label{eq:polish}
\end{equation}
To prove~\eqref{eq:polish}, define $P(x)=\sum_{i=1}^n a_i x^{i-1}$.
Then, $xP(x)^2 = \sum_{i=1}^n \sum_{j=1}^n a_i a_j x^{i+j-1}$
(by expanding the square).
Since $\I(x^{i+j-1})=1/(i+j)$, this yields
\[
  \sum_{i=1}^n\sum_{j=1}^n\frac{a_i a_j}{i+j}
  =\I\bigl(xP(x)^2\bigr)
  =\sum_{k=1}^s w_k t_k P(t_k)^2 \ \geq\ 0,
\]
where the last equality uses a quadrature rule in degree
$\leq 2n-1$. Each coefficient $w_k t_k$ is a positive rational number
and thus $\geq 0$ in $K$.

In fact, equality holds only if $a_1=a_2=\cdots=a_n=0$. To see this, apply
the same rule on each of the $n$ intervals $[(r-1)/n,r/n]$,
$1\leq r\leq n$. Their integrals are nonnegative and add up to
$\I(xP(x)^2)$. If the sum is zero, every sampled value of $P$ is zero,
since every sampling point is strictly positive and every weight is
positive. There is at least one sampling point in the interior of each
interval, giving $n$ distinct roots of a polynomial of degree at most
$n-1$. Thus $P=0$. This proves positive definiteness of the shifted
Hilbert matrix $\bigl(1/(i+j)\bigr)_{1\leq i,j\leq n}$ over $K$.

\section{Nonnegativity at the endpoints}\label{app.endpoints}

For $a<b$, the open interval $(a,b)$ suffices in the hypothesis of
Corollary~\ref{cor.int-nonneg}. In fact, one can recover the sign of a
nonzero endpoint value from a single interior sample.

\begin{proposition}\label{prop.endpoints}
Let $K$ be a totally ordered field, let $a<b$ in $K$, and let
$p\in K[x]$. If $p(x)\geq0$ for every $a<x<b$, then $p(a)\geq0$
and $p(b)\geq0$.
\end{proposition}

\begin{proof}
For the left endpoint, assume $p(a)\ne0$, since the conclusion is
immediate if $p(a)=0$. Normalize the polynomial by writing
\[
  q(t)=\frac{p(a+(b-a)t)}{p(a)}=1+\sum_{i=1}^d c_i t^i .
\]
Thus, for each $s \in K$, we have $p(a)=p(a+(b-a)s)/q(s)$ if $q(s)$
is nonzero.
We seek $0<s<1$ such that $q(s)>0$. Take
\[
  s=\frac{1}{2+d+\sum_{i=1}^d c_i^2}.
\]
Then $0<s\leq 1/2$. For each $1\leq i\leq d$, expanding
$(c_i+s^{i-1})^2\geq0$ gives
\[
  2c_i s^{i-1}\geq -c_i^2-s^{2i-2}\geq -c_i^2-1 .
\]
Multiplying this by $s/2$ and summing over $i$, and then adding $1$, we obtain
\[
  1 + \sum_{i=1}^d c_i s^i \geq 1 - \dfrac{s}{2}\left(\sum_{i=1}^d c_i^2 + d\right)
  = \dfrac12 + s
\]
by the definition of $s$. Since the left-hand side is $q(s)$, we thus have found
\[
  q(s)\geq \frac12+s>0 .
\]
But $a<a+(b-a)s<b$ (because $0<s\leq 1/2<1$), so that
$p(a+(b-a)s) \geq 0$, since we assumed
that $p(x)\geq0$ for every $a<x<b$.
Since $q(s)>0$, we can divide by it and obtain
$p(a)=p(a+(b-a)s)/q(s)\geq0$.
Applying this conclusion to the polynomial $p(a+b-x)$ gives
$p(b)\geq0$ as well.
\end{proof}

\paragraph{Partially ordered fields.}
The same proof works in a partially ordered field in which every square
is nonnegative. Indeed, in such a field, the reciprocal of any $z>0$ is positive:
$z^{-1}=z(z^{-1})^2$ is nonzero and nonnegative. This justifies both
taking the reciprocal in the definition of $s$ and dividing by $q(s)$.

\paragraph{Failure in partially ordered rings.}
Order the commutative $\Q$-algebra $\Q(T)$ (the field of univariate
rational functions with rational coefficients) by eventual sign at
positive infinity, so that $T$ exceeds
every integer. This makes $\Q(T)$ a totally ordered field.
The polynomial $p(x)=Tx-1$ satisfies $p(r)>0$ for every
rational $0<r<1$, yet $p(0)=-1<0$. In the field, the interior sample
$x=1/(2T)$ gives $p(x)=-1/2<0$, so Proposition~\ref{prop.endpoints}
does not apply. However, in the ordered subring $\Q[T]$,
every element between $0$ and $1$ is rational, since the absolute value of
every nonconstant polynomial in $T$ exceeds $1$. Thus the same $p$
is positive on the entire open interval of this ring and negative at
its left endpoint.
This shows that Proposition~\ref{prop.endpoints} cannot be generalized
to partially ordered $\Q$-algebras $R$ (even with the property
$\Q_{\geq0}\cdot 1_R\subseteq R_{\geq0}$), and that there is no
positive-quadrature-like rule for $p(a)$ in terms of $p(a+t(b-a))$
with rational $t \in (0,1)$.

\section{A question}

Let $K$ be a totally ordered field, and let $p(t)=\sum_{i=0}^d c_i t^i$
with $c_0,c_1,\ldots,c_d\in K$. Suppose that $p(t)\geq0$ for every
$t\in K$ with $0<t<1$. Corollary~\ref{cor.int-nonneg}, applied with
$a=0$ and $b=1$, gives $\sum_{i=0}^d c_i/(i+1)\geq0$.

Over $\RR$ we have, more generally, the weighted inequality
\begin{equation}
  \sum_{i=0}^d \frac{c_i}{i+y}\geq0
  \qquad\text{for every $y>0$.}
  \label{eq:weighted-question}
\end{equation}
Indeed, the sum equals $\int_0^1 t^{y-1}p(t)\,dt$. The integrand
is nonnegative on $(0,1)$, and the integral converges also for $0<y<1$.

Tarski's transfer principle gives~\eqref{eq:weighted-question} over
every real closed field~\cite[\S4.2, p.~139]{PrestelDelzell}.\footnote{The
same text gives Artin's solution of Hilbert's seventeenth problem in
Theorem~4.2.5. That theorem represents globally nonnegative
polynomials over a real closed field as sums of squares of rational
functions.} To see
why it applies, fix $d$ and clear the positive denominator
$\prod_{j=0}^d(y+j)$. The implication from $p(t)\geq0$ for all $0<t<1$
to~\eqref{eq:weighted-question}, quantified over $c_0,\ldots,c_d$ and
$y>0$, is then a first-order sentence in the language of ordered fields.

For a general totally ordered field $K$, passing to its real closure
can enlarge the interval on which the hypothesis must hold. For example,
take $K=\Q(T)$ with the order used in Section~\ref{app.endpoints},
and put $g(t)=(2t^2-1)^2-1/T$. Every $t\in K$ with $0<t<1$ is a
bounded rational function of $T$, so its limit as $T\to+\infty$ is
a rational number $r$. Since $2r^2\ne1$, the limit of $g(t)$ is
$(2r^2-1)^2>0$. Thus $g(t)>0$ throughout $(0,1)$ in $K$.
In the real closure, however, $t=1/\sqrt{2}$ belongs to $(0,1)$
and gives $g(t)=-1/T<0$.

Can one give an elementary proof of~\eqref{eq:weighted-question} that
works directly over an arbitrary totally ordered field $K$?

\end{document}